\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem,xcolor,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{navy}{HTML}{173B51}
\definecolor{teal}{HTML}{006D67}
\definecolor{rust}{HTML}{A34826}
\usepackage[colorlinks,allcolors=navy]{hyperref}
\hypersetup{pdftitle={Minimax rates for finite experiments},pdfauthor={Ryan Saklad}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\RR}{\mathbb R}
\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\DD}{\mathcal D}
\newcommand{\MM}{\mathcal M}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\doop}{\operatorname{do}}

\newcommand{\ind}{\mathbf 1}
\setlist{topsep=4pt,itemsep=2pt}
\allowdisplaybreaks[1]
\title{\vspace{-2em}Minimax rates for finite experiments}
\author{Ryan Saklad}
\date{December 2026\vspace{-.7em}}
\begin{document}
\maketitle

\begin{abstract}
\noindent
A statistician chooses one of finitely many studies for each new subject.
Each study has finitely many possible outcomes. We classify the minimax
expected error for estimating a vector in the maximum norm when polynomial
conditions describe the attainable study laws and target values. The error
is always infinite, has order $n^{-\alpha/2}$ for a rational
$\alpha\in[0,1]$, decays exponentially, or becomes zero after finitely
many observations. For rational input data the case and exponent are
computable. No convexity, identifiability or closedness assumption is
needed.
Every rational exponent in the classification occurs for a randomized
binary treatment and a binary response. The studies record overlapping
subsets of a single population. All variables are binary, every variable
is measured somewhere, and the slow rates persist when all conditional
probabilities are arbitrarily close to one half.
\end{abstract}

\section{What determines a sampling rate?}\label{sec:question}

A trial records treatment and several intermediate measurements. Another
study records those measurements and the final outcome. No subject has a
record containing both treatment and outcome. Even if the exact tables
determine the treatment effect, how accurately can we learn it from $n$
subjects?

The answer can depend sharply on which measurements appear together.
In one example the intermediate measurements are arranged at six sites,\label{ex:six}
in two rows and three columns. Studies record a row or a column at a time,
together with information specified in Section~\ref{sec:design}.
The best worst-case error has order $n^{-1/4}$. With three rows and four
columns the order becomes $n^{-1/6}$. Each example uses a known graph,
fair treatment assignment and strictly positive probabilities. The
statistician may choose the next study after seeing all the earlier data.

Why is this difficult even when every reported cell has a fixed positive
lower bound? In the six-site example two models can differ by order $t$
in the effect, yet by at most order $t^2$ in each study.
This makes the models hard to distinguish
at $t\asymp n^{-1/4}$. The main work in proving that the rate is exact is
to show that no two models can hide a larger discrepancy. We will reduce
this step to two different ways of covering the same set.

\subsection*{The experiment}

Fix a nonempty set of models. Each model $u$ specifies a law $P_{uj}$
for each of $s\ge1$ studies and a target $y_u\in\RR^d$, with $d\ge1$.
Each study has at most $K$ possible outcomes. A common alphabet of size
$K$ suffices by adding unused symbols. The experiment is described by
the relation
\[
        \DD=\{(P_{u1},\ldots,P_{us},y_u):u\text{ a model}\}.
\]
There may be several target values at the same tuple of laws.

Fix $n\ge1$. In each of $n$ rounds a rule draws the next study from a distribution
depending on the past study choices and outcomes. Given this history and
the chosen study $j$, the new observation is a fresh draw from $P_{uj}$.
The rule reports a vector $\widehat y$ from the history. Write
\[
    R_n=\inf_{\text{rules and estimates}}\;
                    \sup_u \EE_u\|\widehat y-y_u\|_\infty .
\]
The estimate need not be a possible target value. A randomized terminal
answer cannot help, by convexity of the loss. Private randomization
retained across rounds gives the same class for purposes of this risk.
At a fixed history the likelihood of the observed outcomes factors out
of the law of any seed consistent with the study choices. Thus the
conditional seed law can be taken independent of the model, and one may
use the resulting choice probabilities and conditional mean answer.
Histories impossible under every model may be handled arbitrarily.

Call $\DD$ \emph{semialgebraic} if it is given by a finite Boolean
combination of polynomial equalities and inequalities over the reals.
In particular, parameters subject to such conditions may be projected
out by the Tarski--Seidenberg theorem~\cite{tarski,seidenberg,bcr};
Geiger and Meek~\cite{geigermeek} apply real quantifier elimination to
identifiability and bounds in discrete graphical models.
Manski~\cite{manski}, Balke and Pearl~\cite{balke}, and
Duarte et al.~\cite{duarte} study partial identification and polynomial
bounds for causal effects in discrete settings.

\begin{theorem}[Classification]\label{thm:classification}
If $\DD$ is semialgebraic, exactly one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $R_n=\infty$ for every $n$.
\item $R_n\asymp n^{-\alpha/2}$ for one rational
      $\alpha\in[0,1]$.
\item $c a^n\le R_n\le C b^n$ for some $0<a\le b<1$ and $c,C>0$.
\item $R_n=0$ for $n\ge s$.
\end{enumerate}
Here and below $\asymp$ allows positive constants depending on the fixed
experiment, uniformly for $n\ge1$. With a description by polynomials
with rational coefficients one can decide the case and compute $\alpha$
in case \textup{(ii)}.
\end{theorem}

Thus a risk of smaller order than $n^{-1/2}$ must decrease at least
exponentially. In case (ii), $\alpha=0$ means a positive limiting error.
For positive $\alpha$ the exponent of the risk is half the order of a
Hellinger modulus. Even when the best rule is adaptive, choosing studies
uniformly and independently is enough to attain the power.

\begin{theorem}[Realization by binary studies]\label{thm:realization}
For every rational $\alpha\in[0,1]$ there is a finite acyclic graph of
binary variables with independent local randomness, a fair binary
treatment $T$ and a binary response $Z$ for which the average effect
\begin{equation}\label{eq:effect}
   \Delta=\PP(Z=1\mid\doop(T=1))-\PP(Z=1\mid\doop(T=-1))
\end{equation}
has minimax expected absolute error of order $n^{-\alpha/2}$.
Each study observes a subset of the variables. Every variable appears
in some study, and no study observes both $T$ and $Z$.

Apart from the prescribed randomization, the local probability tables
are unrestricted. The same design has the same order if every local
entry must be at least $\delta$, for any fixed $0\le\delta<1/2$.
For $\alpha>0$ the studies determine both response probabilities, even
allowing zero entries. The rate persists under any lower bound on
reported cells strictly below the smallest such cell at independent
fair coins.
\end{theorem}

In particular the exponent does not require a carefully chosen
parameterization of a conditional probability table. For each design
it follows from the graph and the lists of measurements. Constants and
the number of recorded cells can depend on the design. The statement
keeps that design fixed as the sample size grows.

\paragraph{Overview of the proofs.}
Section~\ref{sec:modulus} reduces the adaptive minimax risk to a
two-point Hellinger modulus via a finite-alphabet concentration bound
under uniform study selection. Section~\ref{sec:proof} applies real
quantifier elimination and the univariate semialgebraic growth dichotomy
to prove Theorem~\ref{thm:classification}. Section~\ref{sec:design}
introduces the binary overlapping-study designs and relates them to
prior work on identification from partial observations.
Section~\ref{sec:scalar} reduces the Hellinger modulus of these designs
to a scalar shift problem, and Section~\ref{sec:covers} reads every
rational exponent directly from two covers of a grid and one extra block
of sites.

\section{The error from pairs of models}\label{sec:modulus}

For probability vectors on the same alphabet write
\[
 H(P,Q)^2=\sum_x(\sqrt{P(x)}-\sqrt{Q(x)})^2,\qquad
 d(u,v)=\max_j H(P_{uj},P_{vj}).
\]
For $h\ge0$ set
\begin{equation}\label{eq:modulus}
 \omega(h)=\sup_{d(u,v)\le h}\|y_u-y_v\|_\infty,\qquad
 \omega_*=\inf_{h>0}\omega(h).
\end{equation}
The distinction between $\omega(0)$ and $\omega_*$ matters if the
model class omits boundary points.

The use of a Hellinger modulus for minimax rates goes back to Donoho
and Liu~\cite[Theorems 2.1 and 3.1, Section 5]{donoho}. Their paper
develops the linear convex case and examines nonlinear examples.
Polyanskiy and Wu~\cite[Theorem 1]{pw} obtain tight two-point bounds
under affine and convex hypotheses. Cai and Low~\cite[Theorem 4]{cailow}
give modulus bounds for linear functionals on finite unions of
pairwise intersecting closed convex sets in Gaussian experiments.
Rohde and Steinberger~\cite{rohde}
study the change of modulus under local privacy. Our upper bound uses
the finiteness of the set of study outcomes to estimate all probabilities
at once. It applies to arbitrary relations $\DD$.

\begin{proposition}[Two-sided bounds]\label{prop:bounds}
For every experiment above, $n\ge1$ and $0<h<1/\sqrt n$,
\begin{equation}\label{eq:bounds}
 \frac{1-h\sqrt n}{2}\,\omega(h)
 \ \le\ R_n\ \le\
 \int_0^\infty e^{-t}\,\omega\bigl(r_n(t)\bigr)\,dt ,
 \qquad r_n(t)=3\sqrt{\frac{s(sK+t)}{n}} .
\end{equation}
Under independent uniform study choices one estimate satisfies,
simultaneously for all models and all $t\ge0$,
\begin{equation}\label{eq:tail}
  \PP_u\bigl(\|\widehat y-y_u\|_\infty>\omega(r_n(t))\bigr)\le e^{-t}.
\end{equation}
\end{proposition}

\begin{proof}
\emph{Lower bound.}
Use Le Cam's two-point method~\cite{lecam,tsybakov,donoho,pw}. Write
$\rho(P,Q)=\sum_x\sqrt{P(x)Q(x)}=1-H(P,Q)^2/2$.
If every study has affinity at least $\rho_0\ge0$ between two models,
the laws of their histories have affinity at least $\rho_0^n$.
Indeed, at a common history the next choice probabilities agree,
so the conditional affinity of the next study and observation is an
average of the study affinities. Summing over the last round and
iterating proves the claim.

For any two laws, Cauchy--Schwarz applied to the product of the sum and
difference of their square roots gives
$\TV(P,Q)\le\sqrt{1-\rho(P,Q)^2}\le H(P,Q)$, with
$\TV=\tfrac12\|P-Q\|_1$. If $d(u,v)\le h$ then the history affinity is
at least $(1-h^2/2)^n\ge1-nh^2/2$. Thus the pointwise minimum of the
two history laws has mass at least $1-h\sqrt n$. On that common mass
the sum of the errors is at least $\|y_u-y_v\|_\infty$. Take half the
sum of the risks and then the supremum over pairs.

\emph{Upper bound.}
Under uniform choices a study and observation together have law
$P(j,x)=P_{uj}(x)/s$. Let $\widehat P$ be the empirical law of the $n$
draws. We need the following concentration inequality.
\begin{equation}\label{eq:concentration}
 \PP\{n H(\widehat P,P)^2>2.1sK+2t\}\le e^{-t}.
\end{equation}
Agrawal~\cite[Theorem I.3]{agrawal} gives a stronger exponential
moment bound for the empirical relative entropy. We give a short
elementary proof of~\eqref{eq:concentration} by sequential binomial
conditioning.

List the $M\le sK$ cells of positive probability. Expose the counts
one at a time. Conditional on the counts already exposed, the next is
binomial with the remaining sample size $m$ and the conditional cell
probability $v$. The chain rule writes
$n\KL(\widehat P\|P)=\sum_{i<M}D_i$, where
$D_i=m\KL(\mathrm{Bern}(\widehat v)\|\mathrm{Bern}(v))$ and
$\widehat v$ is the observed share of the remaining draws.
Set $D_i=0$ if $m=0$. The binomial Chernoff bounds~\cite{chernoff} give
$\PP(D_i>z\mid\text{past})\le\min(1,2e^{-z})$. Indeed for $m>0$ each
nonempty tail starts at a share $w$ with divergence at least $z/m$.
Markov's inequality applied to an exponential bounds that tail by the infimum of
$(1-v+ve^a)^m e^{-amw}$ over $a$ of the appropriate sign.
The infimum is $\exp(-m\KL(\mathrm{Bern}(w)\|\mathrm{Bern}(v)))$,
including the endpoints by limits. Integrating the tail bound,
\[
 \EE(e^{D_i/2}\mid\text{past})
 \le 1+\tfrac12\int_0^\infty e^{z/2}\min(1,2e^{-z})\,dz=2\sqrt2 .
\]
Iterate, use Markov's inequality and note that $3\log 2<2.1$.
This proves~\eqref{eq:concentration} since
$H^2\le-2\log\rho\le\KL$ by Jensen's inequality.

At each possible empirical law, choose a model whose joint law under
uniform study choice is within $1/(10\sqrt n)$ of the infimum
Hellinger distance to $\widehat P$. Return that model's target. Only
finitely many choices are needed, even if the infimum is unattained.
By the triangle inequality the joint laws of the chosen and true models
are at distance at most $2H(\widehat P,P)+1/(10\sqrt n)$. Squaring
the joint distance averages the squared distances for the studies.
Since $2\sqrt{2.1sK+2t}+.1\le3\sqrt{sK+t}$, this proves
\eqref{eq:tail}. Finally, for $E$ exponential of mean one, the error is
stochastically bounded by $\omega(r_n(E))$. Indeed for each threshold
$x$ apply~\eqref{eq:tail} at every $t$ with $\omega(r_n(t))\le x$ and
take the infimum of those tail bounds. This also handles jumps. Taking
expectations gives~\eqref{eq:bounds}.
\end{proof}

\begin{corollary}[Reading a power from the modulus]\label{cor:rates}
For every $\beta>0$,
\[
\begin{aligned}
 R_n=O(n^{-\beta/2})&\quad\Longleftrightarrow\quad
                    \omega(h)=O(h^\beta),\\
 R_n=o(n^{-\beta/2})&\quad\Longleftrightarrow\quad
                    \omega(h)=o(h^\beta),
\end{aligned}
\qquad h\downarrow0 .
\]
\end{corollary}
\begin{proof}
If $\omega(h)$ is finite at even one positive $h$, the target is
bounded. The square-root probability vectors lie in a bounded
finite-dimensional set, so finitely many balls of radius $h$ centered
at models cover all models in the distance $d$. Compare each target
with that of a center. Thus a local upper bound
$\omega(h)\le C h^\beta$ can be extended to all $h>0$ by increasing
$C$. Integrating in~\eqref{eq:bounds} gives the desired power since
$\int_0^\infty e^{-t}(sK+t)^{\beta/2}\,dt<\infty$.
For little $o$, use any positive constant for sufficiently small $h$.
The part of the integral outside that range is exponentially small,
by boundedness. Conversely, taking $h_n=1/(2\sqrt n)$ gives
$\omega(h_n)\le4R_n$. Monotonicity and $h_n/h_{n+1}\to1$ extend
either assertion to all small $h$.
\end{proof}

\paragraph{The boundary case.}\label{par:boundary}
For bounded scalar targets, Spencerbot15's theorem on the residual error
of a tool menu~\cite{toolmenu} gives the limit $\omega_*/2$ when each
batch has size one. Its midpoint argument extends to bounded vectors
under maximum-norm loss. Letting $h\downarrow0$ in~\eqref{eq:bounds}
gives $R_n\ge\omega_*/2$. Under uniform study selection, retain models
whose joint law of study and outcome is within Hellinger distance
$n^{-1/4}$ of the empirical law. Return the midpoint of each coordinate
range, or zero if no model remains. By~\eqref{eq:concentration} the true
model is retained with probability tending uniformly to one. On that
event the error is at most $\omega(2\sqrt{s}\,n^{-1/4})/2$. Boundedness
then gives $R_n\to\omega_*/2$.

Each fixed rule and estimate has continuous risk on the law--target
pairs, so taking their joint closure preserves $R_n$ at every sample
size. By compactness, $\omega_*$ is the maximum gap among pairs in this
closure with identical study laws.

In the two-point case with identical observations the midpoint is
already minimax. For the corresponding squared-loss calculation and
a study that can distinguish the two points by occasional calibration,
see de Gusm\~ao, Teixeira and de Oliveira~\cite[Section 2 and Theorem 4]{gusmao}.

\label{ex:rare}For instance, let a trial assign treatment with an unknown probability
in $(0,1)$ and observe treatment and a binary response. Both arm means
are free in $[0,1]$. The exact law determines their difference. Yet
by sending the treatment probability to zero one can hide a unit
change in the treated mean. In the closure at least one arm is still
observed, so the limiting gap is exactly one. The minimax error tends
to $1/2$. This missing-boundary phenomenon illustrates the role of
the joint closure above. Bounding both arm assignment probabilities away
from zero would remove it. For a different obstruction to uniform
consistency with continuous covariates see Robins and Ritov~\cite{ritov}
and the discussion in~\cite{aronow}. Khan and Tamer~\cite{khan} trace
slow rates in weighted moment models to support and tail conditions.
The grid examples below have finite alphabets and fair treatment.

\section{Why the powers are rational}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{thm:classification}]
For an unbounded target the finite covering argument above gives
$\omega(h)=\infty$ at each positive radius. Thus~\eqref{eq:bounds}
gives case (i).
A bounded target gives finite risk by the constant estimate zero.
Assume henceforth that the target is bounded.

\paragraph{The order at zero.}
The graph of $\omega$ for $h>0$ is semialgebraic. Use nonnegative
variables for square roots, and describe the supremum by requiring
an upper bound and the failure of every strictly smaller bound.
This is a first-order description over the reals. Quantifier elimination
applies even when the supremum is unattained.
By monotonicity $\omega$ either vanishes on a neighborhood of zero
or is positive for every $h>0$. In the latter case the one-variable
growth dichotomy~\cite[Lemma 2.2]{leepham}%
~\cite[Lemma 2.3]{pham} gives
\begin{equation}\label{eq:growth}
                \omega(h)\sim c h^\alpha
       \qquad(c>0,\ \alpha\text{ rational},\ \alpha\ge0).
\end{equation}
The last inequality follows from boundedness.

\paragraph{Why $\alpha\le1$.}
Suppose $\alpha>1$. Write $r_u$ for the vector of square roots of all
study probabilities. For a fixed target coordinate $z_u$, every pair
in the closure of $\{(r_u,z_u)\}$ satisfies
\[
          |z-z'|\le C\|r-r'\|_2^\alpha .
\]
Indeed $d$ is at most the Euclidean distance on these vectors and the
local bound extends globally. If there are infinitely many values of
the coordinate, its semialgebraic image contains a nondegenerate closed
interval. For each $z$ in this interval choose the lexicographically
first $r(z)$ paired with it in the closure. This exists by compactness
and is semialgebraic by quantifier elimination. Its coordinates are
bounded and piecewise monotone with finitely many pieces
\cite[Lemma 2.1]{pham}. Hence the curve has finite total variation $V$.
Divide the interval, of length $b$, into $k$ equal parts. On at least
one part the two endpoint vectors are at distance at most $V/k$.
Consequently $b/k\le C(V/k)^\alpha$ for every $k$, a contradiction.
Each coordinate therefore takes finitely many values. Then $\omega$
takes finitely many values as well, and its convergence to zero forces
it to vanish near zero, contradicting~\eqref{eq:growth}.

For $\alpha>0$, Corollary~\ref{cor:rates} gives the upper bound in
case (ii). For $\alpha=0$ use boundedness. For the lower bound take
$h=h_0/\sqrt n$ in~\eqref{eq:bounds} with $h_0\le1/2$ small enough
that $\omega(h)\ge c h^\alpha/2$ on $(0,h_0]$.

\paragraph{The separated case.}
Suppose $\omega(h_0)=0$ for some $h_0>0$. A finite cover now shows
that the target has only finitely many values. In~\eqref{eq:bounds}
only $t>n h_0^2/(9s)-sK$ can contribute. This gives an exponential
upper bound.

If two different target values have study laws sharing a possible
outcome in each study, let $\rho_0>0$ be the least of their study
affinities. The common mass of the two history laws is at least
$1-\sqrt{1-\rho_0^{2n}}\ge\rho_0^{2n}/2$. As before,
\begin{equation}\label{eq:overlap}
     R_n\ \ge\ \tfrac14 \rho_0^{2n}\|y_u-y_v\|_\infty .
\end{equation}
This gives case (iii). In the remaining situation every pair of
different target values is separated by disjoint supports in some
study. Observe each study once. All models assigning positive
probability to the resulting history agree on the target, so case (iv)
holds. Conversely~\eqref{eq:overlap} excludes exact recovery at any
finite sample size if this support condition fails. This characterization
of exact recovery uses no polynomial assumption.

\paragraph{Deciding the case.}
The cases are mutually exclusive by their orders, and two distinct
powers cannot be comparable for arbitrarily large $n$. Given rational
coefficients, test boundedness of the target, vanishing of $\omega$
near zero, and the support condition above. These are decidable
sentences over the real numbers~\cite{tarski,seidenberg,bpr}.
In the power case enumerate reduced fractions $p/q\in[0,1]$ and
test whether for some $c,C,\eta>0$,
\[
      c x^p\le\omega(x^q)\le Cx^p\qquad(0<x<\eta).
\]
By~\eqref{eq:growth} precisely one fraction passes, so this search
terminates. We give no running time bound.
\end{proof}

\label{ex:finite}Infinite and finite target sets behave differently. Infinitely many
answers rule out (iii) and (iv) in the classification. For a finite
set of answers, even without semialgebraicity, $\omega$ takes finitely
many values. It either vanishes near zero or has positive limit, giving
(iii), (iv) or (ii) with $\alpha=0$. A single Bernoulli law illustrates
the endpoints. Estimating the odds $p/(1-p)$ over $0<p<1$ has infinite
risk. Estimating $p$ on $\{1/3,2/3\}$ gives exponential risk. On
$\{0,1\}$ one observation is conclusive.

\paragraph{What can happen without polynomial conditions.}\label{ex:flat}
Let one coin have success probability $1/2+\exp(-1/t)$ with
$0<t\le1$ and target $t$. Then $R_n\asymp1/\log n$ for $n\ge2$.
Indeed $H$ is comparable to absolute probability difference on this
range. Write $g(t)=\exp(-1/t)$, extended by $g(0)=0$.
It is increasing and convex on $[0,1/2]$, so there
$g(t)-g(u)\ge g(t-u)$ for $u\le t$. On $[1/2,1]$ the derivative
is bounded below by a positive constant. Splitting an interval at
$1/2$ if necessary gives $\omega(h)=O(1/\log(1/h))$ for small $h$.
Taking $u\downarrow0$ and $g(t)$ a small constant times $h$ gives the
reverse bound. Now use~\eqref{eq:bounds} at $h=1/(2\sqrt n)$ and
split its integral at $\sqrt n$. This proves the claimed order.

\paragraph{Related statistical results.}
Beckert and McFadden~\cite{beckert} relate maximal uniform convergence
rates in parametric estimation to the Hellinger metric.
Belkin and Sinha~\cite[Section 2, Theorem 2.8]{belkin} use polynomial
moments to prove polynomial sample bounds for learning distribution
families up to a neighborhood that allows nonunique parameters.
Heinrich and Kahn~\cite[Theorems 3.2 and 3.3]{heinrich} obtain slow
local minimax powers for mixing measures near mixtures with fewer
components. Singularities also enter the rational coefficient of
$\log n$ in Bayesian stochastic complexity~\cite{watanabe} and the
limiting law of a likelihood ratio test~\cite{drton}.

In different decision problems, Liu~\cite[Theorems 1 and 2]{liu}
classifies adaptive control regret on fixed parameter sets,
and the harmonic prediction problems in~\cite{sadahiro,forbidden}
have rational critical exponents at deterministic noise saturation,
with exclusions for some observation budgets. Here the risk is a
terminal estimation loss on a fixed finite menu with fresh sampling.
The rational power describes the entire minimax order in the polynomial
regime.

\section{A binary experiment made of overlapping records}\label{sec:design}

We now prove Theorem~\ref{thm:realization}. To realize $\alpha=0$,
take just $T\to Z$ and record the two variables in separate studies.
Use response means $\PP(Z=1\mid T=\pm1)=1/2\pm a$ and reverse the
signs in a second model, with $0<a<1/2-\delta$. Both reports are
unchanged while the effects differ by $4a$. For positive exponents
we use a family in which the full study tables do determine the answer.

\paragraph{Background on partial records.}
Lee and Bareinboim~\cite{lee20} study identification from partial
observations. Their later matrix argument~\cite[Proposition 1]{lee21}
shows incompleteness of a proposed procedure. See also Kivva, Novik
and Kiyavash~\cite[Section 4]{kivva}. Toy~\cite[Corollary 4.6]{toy1}
explains decidability at fixed sizes and develops a tensor formulation.
Toy's transfer-matrix argument~\cite[Theorem 6.9]{toy2} obtains equality
of traces from nilpotence. A related result~\cite[Proposition 6.10]{toy2}
gives equal traces when two endomorphisms agree in two coprime powers.
The grid construction below adapts these matrix and trace ideas to
overlapping binary studies.
Blaschke~\cite[Theorems 1 and 2, Section 3]{blaschke} already uses a
four-cycle with attached leaves, observed boundary roots and a tree of
binary gates leading to a response. That sign construction makes
the pooled observations agree. Blaschke asks about exact identification
over unrestricted finite sizes. Here a single response table receives
all intermediate outcomes, and each study has a fixed finite alphabet.

For the statistical problem, Evans
\cite[Corollary 2.11]{evans} relates higher-order contact between
statistical models to slow local testing scales. Bellot~\cite{bellot}
studies instability of causal effects under changes of an observational
law, and Wei, Jha and Page~\cite[Proposition 1]{pac} use separation
of observational laws for a finite-sample lower bound. Here it is the
overlap pattern of the measurements that creates contact of prescribed
order. We prove both a uniform upper bound and a matching lower bound
for a single effect.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
 x=1cm,y=1cm,>=Stealth,
 cause/.style={draw=navy,line width=.7pt,rounded corners=2pt,
   fill=navy!7,minimum width=7.3mm,minimum height=6mm,inner sep=2pt},
 obs/.style={circle,draw=navy,line width=.7pt,minimum size=6.8mm,inner sep=2pt},
 edge/.style={->,line width=.65pt,navy,shorten >=1pt,shorten <=1pt}]
 \node[cause] (Hone) at (0,1.45) {$H_1$};
 \node[cause] (Htwo) at (3.2,1.45) {$H_2$};
 \node[cause] (Hthree) at (3.2,-1.45) {$H_3$};
 \node[cause] (Hfour) at (0,-1.45) {$H_4$};
 \node[obs] (A) at (0,0) {$A$};
 \node[obs] (C) at (1.6,1.45) {$C$};
 \node[obs] (B) at (3.2,0) {$B$};
 \node[obs] (D) at (1.6,-1.45) {$D$};
 \node[cause] (R) at (-1.42,0) {$R_i$};
 \node[obs] (L) at (-2.84,0) {$L_i$};
 \node[cause] (T) at (4.6,0) {$T$};
 \foreach \x/\y in {Hone/A,Hone/C,Htwo/C,Htwo/B,Hthree/B,Hthree/D,Hfour/A,Hfour/D,R/A,R/L,T/B}
   \draw[edge] (\x)--(\y);
 \foreach \col/\row/\site/\tone in {0/1/1/teal,1/1/2/teal,2/1/3/teal,0/0/4/rust,1/0/5/rust,2/0/6/rust}{
  \fill[\tone] ({5.8+.79*\col},{-.78+.79*\row}) rectangle ++(.76,.76)
   node[pos=.5,white,font=\sffamily\small] {\site};}
 \foreach \col/\row/\site/\tone in {0/1/1/teal,1/1/2/rust,2/1/3/navy,0/0/4/teal,1/0/5/rust,2/0/6/navy}{
  \fill[\tone] ({8.75+.79*\col},{-.78+.79*\row}) rectangle ++(.76,.76)
   node[pos=.5,white,font=\sffamily\small] {\site};}
 \node[font=\small] at (6.965,-1.25) {Two rows};
 \node[font=\small] at (9.92,-1.25) {Three columns};
\end{tikzpicture}
\caption{Each site contributes a pair of roots $R_i$ and one leaf $L_i$.
The final response $Z$, omitted from the drawing, has parents $A,C,B,D$
and all the leaves. At right the colors in each array indicate which
sites are measured together. The site numbers match across arrays.}
\label{fig:grid}
\end{figure}

\paragraph{The variables.}
Let $I$ be a nonempty set of $m$ sites. All variables take values in
$\{-1,1\}$. The independent roots are $H_1,\ldots,H_4$, a pair
$R_i=(R_{i0},R_{i1})$ at each site, and a fair treatment $T$.
All individual root variables are independent, including the two in each
pair. Figure~\ref{fig:grid} gives the arrows. Conditional on the roots,
the remaining variables except $Z$ are independent with parents
\[
\begin{array}{c|ccccc}
 &A&C&B&D&L_i\\
\hline
\text{parents}&H_4,H_1,R_I&H_1,H_2&H_2,H_3,T&H_3,H_4&R_i .
\end{array}
\]
The parents of $Z$ are exactly $O=(A,C,B,D,L_I)$.
Each conditional law is an arbitrary binary probability row, even
at parent configurations of probability zero. We use the product of
the root laws and these conditional laws. As $T$ is an independent
root, the two probabilities in~\eqref{eq:effect} are the conditional
probabilities given the two arms.

\paragraph{The records.}
Fix a nonempty collection $\MM$ of nonempty subsets of $I$, called
\emph{masks}. Two studies have the same form for all collections.
One records all roots including $T$, together with $A,C,D$. We call it
the calibration study. The other records $(O,Z)$, pooling the two
treatment arms. For each $J\in\MM$ two further studies record
\begin{equation}\label{eq:records}
\begin{array}{c|c|c}
\text{path and treatment}&\text{boundary roots}&\text{site readings}\\
\hline
 A,C,B,T & H_4,H_3 & L_J,\ R_{I\setminus J}\\
 B,D,A,T & H_2,H_1 & L_J,\ R_{I\setminus J}.
\end{array}
\end{equation}
These are separate draws, including the two paths for the same $J$.
All variables appear in at least one study. No record contains both
$T$ and $Z$.

\paragraph{Two choices of masks.}
In the rectangular example the sites form a $q$ by $q+1$ grid.
Use each row and each column as a mask. With $q=2$ this gives the
two covers pictured in Figure~\ref{fig:grid}, hence five masks and
twelve studies. Keeping just the $A,C,B$ path for each mask gives
seven studies. Both designs have risk of order $n^{-1/4}$.
For any $q\ge2$ the order is $n^{-1/(2q)}$, even if the path is
chosen separately for each mask (Corollary~\ref{cor:onepath}).

For a general exponent $\alpha=p/q$ with $1\le p\le q$, start with
the same rectangle and adjoin a disjoint block of $p$ ordinary sites
and one special site. In addition to the lines use each ordinary
singleton and the entire block as masks. The special site has no
singleton mask. We prove directly that this binary design has minimax
order $n^{-p/(2q)}$, including the endpoint case $p=q=1$.

\section{Reducing the reports to scalar inequalities}\label{sec:scalar}

For $0\le h\le1$ define
\begin{equation}\label{eq:psi}
 \begin{aligned}
 \Psi(h)=\max\quad &|\tau f_\varnothing-f_I|\\
 \text{over}\quad &|\tau|\le1,\quad |f_U|\le1\quad(U\subseteq I),\\
 &|\tau f_U-f_{U\cup J}|\le h
       \quad(J\in\MM,\ U\cap J=\varnothing).
 \end{aligned}
\end{equation}
All variables are real. The maximum exists by compactness. An allowed
step adds a whole mask disjoint from the current set. For a fixed
$\tau$ the constraints are linear, and the sign of the objective can
be chosen by replacing $f$ by $-f$.

\begin{lemma}[Scalar reduction for binary studies]\label{lem:scalar}
The Hellinger modulus of $\Delta$ satisfies
\[
                      c\Psi(h)\le\omega(h)\le C\Psi(h)
                      \qquad(0\le h\le1).
\]
Both bounds also hold for the modulus of any one arm response
probability or any one cell of the arm law of $O$. They hold for the
unrestricted class and for any class containing all models in some
fixed neighborhood of fair rows that satisfy a reported-cell floor
strictly below $2^{-(8+2m)}$. In particular, we may impose such a
floor together with any fixed local floor below $1/2$.
The constants may depend on the design and the restrictions.
\end{lemma}

We first use both paths to bound the scalar products that enter the
effect. We then turn a solution $(\tau,f)$ of~\eqref{eq:psi} into a
pair of binary probability models.

\subsection*{From reports to scalars}

Fix two models at distance at most $h$. Their studies differ in
$\ell^1$ by at most $2h$. Work at a fixed treatment arm $T=t$.
Conditioning on this arm in a study that records $T$ costs at most a
factor of two. We will write $O(h)$ for bounds uniform in the two
models, valid also at $h=0$.

\paragraph{Matching the calibration study.}
Construct a hybrid by taking the roots and the rows of $A,C,D$ from
model 0 and the rows of $B,L_i$ from model 1. For the distribution
of $O$ and each path report, the hybrid and model 1 apply the same
probability kernel to their calibration records. Indeed, given these
records all missing variables needed here can be generated from the
rows of $B,L_i$. A kernel contracts $\ell^1$, so this replacement changes
each required law by $O(h)$. Until we compare the responses, use
subscript 1 for the hybrid.

\paragraph{Products on the square.}
Fix a cell $o=(a,c,b,d,\ell)$ of $O$. Write $\mu_j$ for the common
law of $H_j$. The following matrices have two rows and two columns.
In $A_U$ the selected leaf row comes from model 1 exactly on $U$.
\begin{align*}
 A_U(h_4,h_1)&=\mu_4(h_4)\,\EE_R\!\left[
      P_A(a\mid h_4,h_1,R)
           \prod_{i\in I}P_{L_i,\ind_{\{i\in U\}}}(\ell_i\mid R_i)\right],\\
 C(h_1,h_2)&=\mu_1(h_1)P_C(c\mid h_1,h_2),\\
 B_j(h_2,h_3)&=\mu_2(h_2)P_{B,j}(b\mid h_2,h_3,t)\qquad(j=0,1),\\
 D(h_3,h_4)&=\mu_3(h_3)P_D(d\mid h_3,h_4).
\end{align*}
Set $X_U=A_U C$ and $Y_j=B_jD$. In the trace every root is integrated
once. The two probabilities of $o$ in this arm are therefore
\begin{equation}\label{eq:trace}
                 \tr(X_\varnothing Y_0),\qquad \tr(X_IY_1).
\end{equation}

Let $V=U\cup J$ with $U\cap J=\varnothing$. We claim, entrywise,
\begin{equation}\label{eq:products}
     X_UY_0-X_VY_1=O(h), \qquad Y_0X_U-Y_1X_V=O(h).
\end{equation}
In the first path study keep the specified path outcomes and leaves
on $J$. For each exposed $R_i$, insert the factor
$P_{L_i,\ind_{\{i\in U\}}}(\ell_i\mid R_i)$ and sum out the exposed
pairs. The weights are the same in both studies and lie in $[0,1]$.
The leaves on $J$ use their actual rows. Hence the resulting tables
on $(H_4,H_3)$ are
$A_U C B_0\operatorname{diag}(\mu_3)$ and
$A_V C B_1\operatorname{diag}(\mu_3)$. Multiplying on the right by
the conditional matrix of $D$ gives the first comparison. The other
path similarly gives $B_0 D A_U\operatorname{diag}(\mu_1)$ and
$B_1 D A_V\operatorname{diag}(\mu_1)$. Multiply by the conditional
matrix of $C$. No step divides by a root probability.

\paragraph{Separating the four scalar products.}
In the space at $H_j$ use the basis with columns
$\mu_j$ and $(-1,1)^{\mathsf T}$. Let $P_j$ be its matrix. Its determinant
is one and both $P_j,P_j^{-1}$ have uniformly bounded entries.
Replace $X_U$ by $P_4^{-1}X_U P_2$ and $Y_i$ by $P_2^{-1}Y_i P_4$.
The trace is unchanged, the comparisons in~\eqref{eq:products}
still hold, and all entries remain bounded.
In these coordinates
\[
  \sum_{a,c,\ell}X_U=\sum_{b,d}Y_i=
                 \begin{pmatrix}1&0\\0&0\end{pmatrix}.
\]
Indeed the original sums are $\mu_4\mathbf1^{\mathsf T}$ and
$\mu_2\mathbf1^{\mathsf T}$.

Index the new coordinates by $0,1$. Sum the first product comparison
over $b,d$ and then, separately, over $a,c,\ell$. Its top left entry
controls the change in $(X_U)_{00}$ and in $(Y_0)_{00}$ respectively,
so their product changes by $O(h)$. Now set
\[
 e_{rs}=(X_U)_{rs}(Y_0)_{sr}-(X_V)_{rs}(Y_1)_{sr}.
\]
The diagonals of the two products in~\eqref{eq:products} say that
\emph{every row and column sum} of the array $(e_{rs})$ is $O(h)$.
Since $e_{00}=O(h)$, all four entries are $O(h)$. This is the step
that uses the binary alphabets of the roots on the square.

Fix one entry and write $x_U=(X_U)_{rs}$,
$e=(Y_0)_{sr}$ and $f=(Y_1)_{sr}$. We have
$e x_U-f x_V=O(h)$ on every allowed step. If $|e|\le |f|$ and
$f\ne0$, take $\tau=e/f$ and $g_U=f x_U$. Then
$\tau g_U-g_V=O(h)$ and
$\tau g_\varnothing-g_I=e x_\varnothing-f x_I$.
If $|e|>|f|$, use $\tau=f/e$ and $g_U=e x_{I\setminus U}$.
Complementation reverses each step and negates the endpoint difference.
If both scalars vanish the contribution is zero. Divide $g$ by one
fixed sufficiently large constant to make it feasible in~\eqref{eq:psi}.
Summing the resulting four bounds controls the trace difference
by $C\Psi(h)$.

\paragraph{Recovering the response.}
Return to the original pair of models. The hybrid error is absorbed
since $\Psi(h)\ge h$ by taking $\tau=0$ and all coefficients equal to
$h$. Thus the two arm laws $Q_t,Q'_t$ of $O$ satisfy
$\|Q_t-Q'_t\|_1\le C\Psi(h)$. Write
$\pi=(Q_1+Q_{-1})/2$ and $g(o)=\PP(Z=1\mid O=o)$, with primed
versions for the second model. The pooled study gives
\[
 \sum_o\pi(o)|g(o)-g'(o)|
  \le \|\pi g-\pi'g'\|_1+\|\pi-\pi'\|_1\le4h.
\]
Since $Q_t\le2\pi$, the difference of the two arm response probabilities
is bounded by $\|Q_t-Q'_t\|_1+8h$, even if some pooled cells vanish.
This proves the upper bound.

\subsection*{From scalars back to probability models}

Choose a maximizer $(\tau,f)$ in~\eqref{eq:psi}. We construct the two
models by a multilinear sign expansion; for the closely related use of
independent signs on internal edges, a treatment factor at one vertex
and identical pooled observations, see Blaschke~\cite[Section 3]{blaschke}.

In both models all roots are independent fair signs. Put
\[
       F(R)=\sum_{U\subseteq I} f_U\prod_{i\in I}R_{i,\ind_{\{i\in U\}}},
                  \qquad (\gamma_0,\gamma_1)=(\tau,1).
\]
In model $j$ use the following conditional means, where $0<\lambda<1$
is a small constant.
\begin{equation}\label{eq:signs}
\begin{array}{c|l@{\qquad}c|l}
 A&\lambda H_4 H_1 F(R)&C&\lambda H_1 H_2\\
 B&\lambda T H_2H_3\gamma_j&D&\lambda H_3 H_4\\
 L_i&\lambda R_{ij}&Z&\lambda\prod_{w\in O}w
\end{array}
\end{equation}
A sign with mean $m'$ assigns probability $(1+w m')/2$ to $w$.
Since $|F|\le2^m$, these rows can be made uniformly as close to fair
as desired, independently of $h,\tau,f$. The calibration records the
same law in the two models.

\paragraph{What a path reveals.}
Expand the product of the sign probabilities at a fixed reported cell
and divide by its probability under independent fair coins. In the
first path the unobserved $H_1,H_2$ must each occur an even number
of times. Thus a surviving term uses all three path means or none.
With none, a selected leaf would leave an unpaired root and the term
would vanish. With all three, the term from $F$ includes one sign per
site. On $J$ it must be paired with the leaf mean and hence select
coordinate $j$ at every site there. The remaining terms are indexed
by $U\subseteq I\setminus J$. For each such term the two coefficients,
apart from their common sign and factor $\lambda^{3+|J|}$, are
$\tau f_U$ and $f_{U\cup J}$. The second path gives the same conclusion
with $H_3,H_4$ unobserved. Thus summing at most $2^m$ terms gives, at every path cell $x$ with
fair probability $u_x$,
\begin{equation}\label{eq:pathbound}
 |P_0(x)-P_1(x)|
       \le u_x\,2^m\lambda^3 h .
\end{equation}

\paragraph{What the effect reveals.}
When all $H$ and $R$ roots are integrated out, the same parity argument
around the square selects either none or all four central means.
In the latter case it selects every leaf. Let
$\chi(o)$ be the product of the signs in $o$ and put
$U_0=\varnothing,\ U_1=I$. In arm $t$,
\begin{equation}\label{eq:armformula}
       Q_{j,t}(o)=2^{-(m+4)}
       \left(1+\lambda^{m+4}\gamma_j f_{U_j}\,t\chi(o)\right).
\end{equation}
Averaging over $t$ makes $O$ uniform, so the pooled study also agrees.
Equation~\eqref{eq:armformula} gives a gap of
$2^{-(m+4)}\lambda^{m+4}\Psi(h)$ at every arm cell.
The probability of $Z=1$ in each arm is
$(1+\lambda\,\EE_{j,t}\chi(O))/2$. The two models thus differ by
$\lambda^{m+5}\Psi(h)/2$ in each arm response probability.
The signs are opposite in the two arms, so
\begin{equation}\label{eq:contrast}
          |\Delta_0-\Delta_1|
             =\lambda^{m+5}|\tau f_\varnothing-f_I| .
\end{equation}

The calibration record has $8+2m$ bits, a path record has
$6+2m-|J|$ bits, and the pooled record has $5+m$ bits.
Thus the smallest fair cell has mass $2^{-(8+2m)}$. By taking
$\lambda$ small we can ensure any claimed floors and also
$P_1(x)\ge u_x/2$ for every cell. Indeed each full assignment then
has probability arbitrarily close to its fair probability, uniformly
over all feasible coefficients. Reduce $\lambda$ further so that
$\sqrt2\,2^m\lambda^3\le1$. By~\eqref{eq:pathbound},
\[
      H(P_0,P_1)^2\le\sum_x
                \frac{(P_0(x)-P_1(x))^2}{P_1(x)}\le h^2
\]
on each path. Together with~\eqref{eq:contrast} this proves the lower
bound in Lemma~\ref{lem:scalar}.\hfill$\square$

\section{Two covers and an arbitrary rational power}\label{sec:covers}

The exponent can now be computed without fitting a probability model.
We give the short calculation because it explains the separate roles
of the denominator and numerator.

\begin{proof}[Proof of Theorem~\ref{thm:realization} for $\alpha>0$]
Let $G$ denote the $q$ by $q+1$ rectangle. For any feasible
$(\tau,f)$, adding $l$ disjoint masks to a starting set disjoint
from all of them gives an error of at most $lh$ in the relation
$f_{\mathrm{end}}=\tau^l f_{\mathrm{start}}$, since $|\tau|\le1$.
Starting from any $S$ disjoint from $G$, add all rows, or instead
all columns. Comparing the answers at $S\cup G$ gives
\begin{equation}\label{eq:twocovers}
                  |\tau|^q|1-\tau|\,|f_S|\le(2q+1)h.
\end{equation}

\paragraph{The upper bound.}
For the extra block $B_*$ with special site $*$, adding the whole
block to the empty set or adding its $p$ ordinary singletons to
$\{*\}$ gives
\[
      \tau f_\varnothing=f_{B_*}+O(h)
                    =\tau^p f_{\{*\}}+O(h).
\]
Also $f_I=\tau^q f_{B_*}+O(h)$ by adding the rows. Consequently
\begin{align}
 |\tau f_\varnothing-f_I|
   &\le |\tau|^p |1-\tau^q|\,|f_{\{*\}}|+O(h)\nonumber\\
   &\le q|\tau|^p |1-\tau|\,|f_{\{*\}}|+O(h)
       =O(h^{p/q}).\label{eq:interpolation}
\end{align}
For the last step put $a=|1-\tau|\,|f_{\{*\}}|\le2$. By
\eqref{eq:twocovers}, $|\tau|^p a$ is at most
$((2q+1)h)^{p/q}2^{1-p/q}$.
On the bare grid, $f_G=\tau^q f_\varnothing+O(h)$, so use
$|\tau-\tau^q|\le(q-1)|\tau||1-\tau|$ and
\eqref{eq:twocovers} with $S=\varnothing$ to get $O(h^{1/q})$.

\paragraph{The matching coefficients.}
For $0<h\le1$ take $\tau=h^{1/q}$. On the rectangle set
$f^\circ_\varnothing=1$, $f^\circ_G=0$ and
$f^\circ_U=\tau^j$ on a nonempty proper union of $j$ rows or of
$j$ columns. Put zero elsewhere. A nonempty proper union of rows
cannot be a union of columns. Adding a disjoint line $J$ therefore gives
\begin{equation}\label{eq:completion}
 \tau f^\circ_U-f^\circ_{U\cup J}=
   \begin{cases}
     \tau^q & U=G\setminus J,\ J\text{ a row},\\
     \tau^{q+1} & U=G\setminus J,\ J\text{ a column},\\
     0&\text{otherwise}.
   \end{cases}
\end{equation}
Indeed any nonempty union disjoint from $J$ and any proper union
containing $J$ must have its orientation. Thus the bare grid is
feasible with endpoint difference $\tau$.

With the extra block, let $b(U)$ count the ordinary sites of $U$ and set
\begin{equation}\label{eq:block}
 f_U=\tau^{\,b(U)+(p-1)\ind_{\{*\notin U\}}}\,f^\circ_{U\cap G}.
\end{equation}
The exponent is nonnegative. It increases by one when a disjoint
ordinary singleton is added and also when the whole block is added.
Thus all extra constraints hold exactly and the errors on the rectangle
are at most $\tau^q=h$. The endpoint difference is $\tau^p$.

By Lemma~\ref{lem:scalar} this yields
$\omega(h)\asymp h^{p/q}$, including the asserted restrictions on
probabilities. At $h=0$ the upper bound forces agreement of both arm
response probabilities. Proposition~\ref{prop:bounds} at
$h=1/(2\sqrt n)$ and Corollary~\ref{cor:rates} give the claimed
minimax rate. The same argument gives $n^{-1/(2q)}$ for the bare grid.
\end{proof}

For instance the two by three array has $q=2$, so the row and column
residuals at completion in~\eqref{eq:completion} have orders
$\tau^2$ and $\tau^3$. The discrepancy in the effect has order $\tau$.
A three by four array with two ordinary sites and one special site
gives $\alpha=2/3$, hence error of order $n^{-1/3}$.
The extra sites change the order of the effect even though the
accuracy required of the grid equations remains $h=\tau^3$.

\newpage
\begin{corollary}[A singularity at positive probabilities]\label{cor:singularity}
For the bare rectangle with $q\ge2$, in every neighborhood
of the fair rows, some model gives a positive report that admits no
first-order linear approximation to the effect, even along feasible
reports. In particular no quotient of two polynomials in the reported
probabilities gives the effect throughout the positive reports with
denominator nonzero there.
\end{corollary}
\begin{proof}
Use the two models in~\eqref{eq:signs} with bare-grid coefficients
$f^\circ$ and let $\tau$ decrease to zero. For fixed small
$\lambda>0$ both report paths are polynomial in $\tau$ and can
be kept in the chosen neighborhood. They have a common positive
report at zero because their distance in cell probabilities is
$O(\tau^q)$. Each is $O(\tau)$ from that report. A common linear
approximation there would give a difference of
$O(\tau^q)+o(\tau)=o(\tau)$ in their effects, contradicting
\eqref{eq:contrast}. A quotient with nonzero denominator is
differentiable there.
\end{proof}

The meeting report need not be the independent fair law. The lower
bound uses pairs of models inside a fixed neighborhood chosen before
$n$ grows. The model pair may change with $n$, as is appropriate for
a minimax assertion.

\begin{corollary}[One path per mask]\label{cor:onepath}
Keep the calibration and pooled studies. For each mask $J$, fix either
row of~\eqref{eq:records} and keep only that path. Lemma~\ref{lem:scalar}
holds for these $2+|\MM|$ studies, with possibly different constants.
Both arm responses remain identified on the bare grid ($q\ge2$) and
the enlarged grid ($1\le p\le q$). The respective minimax orders for
the effect are $n^{-1/(2q)}$ and $n^{-p/(2q)}$, including under the
stated probability floors. Corollary~\ref{cor:singularity} still holds
on the bare grid.
\end{corollary}
\begin{proof}
Calibration and pooling together record every variable. Fix an arm and
a step $V=U\cup J$ with $U\cap J=\varnothing$. The same hybrid and
change of basis give the comparison in~\eqref{eq:products} for the
retained path at every $(a,c,b,d,\ell)$. Write $E=\operatorname{diag}(1,0)$.
For the first path, summing over $b,d$ and separately over $a,c,\ell$
gives
\[
       (X_U-X_V)E=O(h), \qquad E(Y_0-Y_1)=O(h).
\]
These are finite sums of entrywise bounds, even though the weights on
exposed pairs can vary with $\ell$. By boundedness, for each $r=0,1$,
\[
 e_{r0}=(X_U-X_V)_{r0}(Y_0)_{0r}
         +(X_V)_{r0}(Y_0-Y_1)_{0r}=O(h).
\]
The diagonal of the same comparison gives $e_{r0}+e_{r1}=O(h)$.
For the second path the sums instead bound $E(X_U-X_V)$ and
$(Y_0-Y_1)E$ by $O(h)$. Thus $e_{0s}=O(h)$ and the diagonal gives
$e_{0s}+e_{1s}=O(h)$ for each $s=0,1$.

Either choice controls all four entries. For fixed $r,s$ the array
$x_U$ and the two multipliers $e,f$ are common to all steps. The scalar
and pooled bounds therefore apply unchanged, including at $h=0$ and
for degenerate roots. The models in~\eqref{eq:signs} satisfy the bounds
for both paths, and calibration still gives the
smallest fair cell. Hence the same scalar calculation gives the grid
rates and identification. Deleting reports also preserves the common
positive limit and the $O(\tau^q)$ separation of the two report curves
in Corollary~\ref{cor:singularity}, with the effect gap unchanged.
\end{proof}

\section*{Verification and scope}

The classification in Theorem~\ref{thm:classification} has been
verified in Lean~4 with Mathlib~\cite{lean,mathlib}. The study at each
round may be chosen at random given the entire history of studies and
outcomes. The final estimate is a function of that history. The proof
covers the four mutually exclusive cases, uniqueness of the power
exponent and the decision procedure for rational input. It also gives
the modulus bounds of Proposition~\ref{prop:bounds}, the equivalences
in Corollary~\ref{cor:rates}, the boundary limit in
Section~\ref{sec:modulus} and the logarithmic rate for the coin
example in Section~\ref{sec:proof}.

For Theorem~\ref{thm:realization}, the formal proof uses products of
matrices along the two paths. It gives both grid constructions and the
comparison in Lemma~\ref{lem:scalar} with simultaneous lower bounds on
local probabilities and reported cells. The rate under a cell
floor is proved directly for the enlarged grid. On the bare grid it
follows by combining the scalar rate with Lemma~\ref{lem:scalar}.
The proof uses relative errors along each path. The numerical factor
in~\eqref{eq:pathbound} and the interpolation in~\eqref{eq:interpolation}
are derived separately in the text. The formal proofs also cover the
singularity at a positive report in Corollary~\ref{cor:singularity}
and all conclusions of Corollary~\ref{cor:onepath} for every fixed
choice of one path per mask.

One distinction matters for the cell floor. To put all studies on a
common alphabet, the formal proof fills unused positions with independent
fair bits and omits the independent treatment bit from the calibration
record. These bits can be generated or discarded without knowing the
model. The lower bound applies to the cells of the original reports,
including treatment where recorded.

The decision procedure concerns a fixed finite experiment. We give no
complexity bound for the search, no rate uniform in a growing number of
outcomes and no sharp leading constant in the power case.

\paragraph{Use of AI.}
Under the author's direction, Claude Opus 5.6, GPT 6.3 Astra and
Gemini 4 Neon assisted with the mathematical arguments, literature
review, formal proofs and writing.

\clearpage
{\small\raggedright\setlength{\bibsep}{5pt}
}
\end{document}